%% file: main.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hmargin=1in,vmargin=.9in]{geometry}
\usepackage{aimr-frontmatter}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\conv}{conv}
\newcommand{\dd}{d_{\mathrm{BM}}}
\newcommand{\hc}{d_*}
\newcommand{\Gfloor}{G_*}
\newcommand{\supp}[1]{\texttt{\detokenize{#1}}}

\PaperTitle{Global maximizers and high-gap geometry at the second stability switch for symmetric decagons}
\PaperAuthors{Robert Barritz}
\PaperProvisionalPublicVersion{0.6}
\PaperEditionDate{22 December 2026}
\begin{document}
\PaperTitleBlock

\begin{abstract}
At the second stability switch, two symmetric decagons \(P\) and \(S\)
on a contact arc tie in linear Banach--Mazur distance from a common
reference \(B\). We give a computer-assisted comparison over the whole
class of origin-symmetric decagons with ten extreme points, hexagon
distance at most \(129/128\), and centering gap at least the switch
gap. Only the two linear orbits of \(P,S\) attain the tied distance.
A displacement deficit \(e\le10^{-13}\) gives distance excess at most
\(0.0042\sqrt e\) from one of these orbits. The proof also identifies
\(B\) as the unique maximum-gap orbit on the hexagon distance ball.
On the exact distance shell the entire high-gap space, up to linear equivalence, is homeomorphic to a closed five-ball, with the switch-budget level as its boundary. We also give a common-body realization criterion, exact refinements of centered trial prices and a rational example exposing limitations of price-only exclusions.
\end{abstract}

\PaperAssuranceStatus{The results are provisional. This edition extends the published Version 0.5 with topology and additional geometric results. The proof uses
geometric arguments and replayable exact rational certificates. Adversarial
AI review found a coverage error in an earlier proof and checked the
replacement argument and angular certificate. Lean verification of the original comparison
is in progress. The additional results have separate mathematical and computational evidence, with full formal verification still open. Qualified human mathematical examination remains
undocumented. The
claims depend on the written geometry and exact computation described
below and in the support archive.}

\section{Introduction}

The unrestricted vertex index measures the total gauge of the vertices
of a smallest-cost enclosing polygon \cite{BezdekLitvak}. Requiring
a centered parallelogram can increase this cost even for a symmetric
body. At fixed distance from an affine-regular hexagon, the centering
gap gives a second constraint on a distance comparison between shapes.

At the second stability switch a restricted contact arc has two
distinct maxima \(P,S\) of the distance to a reference decagon
\(B\) \cite{BarritzArc}. Both are strict local maxima at the exact
distance and gap among general symmetric decagons
\cite{BarritzLocal}. A local comparison does not decide whether a
farther body occurs elsewhere in the same budget level.

We follow an actual minimizing quadrilateral from an arbitrary eligible
body. Two centered price bounds first reduce all its angular and
height parameters to a small domain. They then produce a loss that
controls the actual vertices and pays for moving the body to a
two-parameter comparison family. The main coverage step handles
oppositely ordered side normals by combining an outer-secant estimate
with a trial through the midpoint of the two top corners. This permits
a full angular cover without assuming that an eligible body is close
to either maximizer. The two price bounds and the support transport
apply to any problem with the same enclosing-strip and normer
hypotheses. Their constants here use the fixed distance
\(129/128\).

The global comparison puts every high-gap body on the exact distance shell in the previously compared component, excluding any farther components. Within that component, localization of actual minimizing enclosures identifies the gap function. A five-chart inverse then describes the full high-gap space. A radial coordinate is the square root of the gap deficit, and four independent transverse coordinates describe its level sets. We also develop contact-realization and centered-trial estimates that explain both the successful exclusion methods and the limits of their relaxations.

\section{Statement and exact comparison bodies}

The gauge is \(N_K(x)=\inf\{t>0:x\in tK\}\).
For an origin-symmetric planar convex body \(K\) with interior let
\(V(K)\) be the infimum of \(\sum N_K(q)\) over the extreme vertices
\(q\) of finite enclosing polygons. Let \(W(K)\) be the same infimum
over centered parallelograms. Put \(G=W-V\) and use the untranslated
linear comparison
\[
 \dd(K,L)=\inf\{r\ge1:K\subseteq A L\subseteq rK,\ A\in GL_2(\mathbb R)\}.
\]
Set
\[
 H=\{(x,y):\max(|x|,|y|,|y-x|)\le1\},\qquad h=1/128,\qquad \hc=1+h.
\]
The exact bodies \(B,P,S\) and budget \(\tau_0\) are specified below.
Let \(g_0=G(B)-\tau_0h^6\).

\begin{theorem}\label{thm:main}
Let \(K=-K\) have exactly ten extreme points and satisfy
\(\dd(K,H)\le \hc\).
\begin{enumerate}
\item \(G(K)\le G(B)\), with equality exactly on the linear orbit of \(B\).
\item If \(G(K)\ge g_0\), then \(\dd(K,B)\le r_0\), where
\[
  \begin{gathered}
  r_0=\dd(P,B)=\dd(S,B),\\
  3.7097639295660529325\cdot10^{-9}<r_0-1<
  3.7097639295660529326\cdot10^{-9}.
  \end{gathered}
\]
Equality holds exactly on the two distinct linear orbits of \(P,S\).
Both bodies have gap \(g_0\), and \(B,P,S\) have hexagon distance
\(\hc\).
\item Under the hypotheses of part 2, let \(e=r_0-\dd(K,B)\).
For \(e\le10^{-13}\),
\[
  \min_{X\in\{P,S\}}\bigl(\dd(K,X)-1\bigr)
  \le 0.0042\sqrt e .
\]
The closed neighborhoods \(\dd(K,X)\le1+2.7\cdot10^{-10}\), for
\(X=P,S\), are disjoint. In either neighborhood, the corresponding
\(X\) satisfies \(e\ge ((\dd(K,X)-1)/0.0042)^2\).
\end{enumerate}
\end{theorem}

\paragraph{The contact shapes.}
In the coordinates of \cite[\S 2]{BarritzArc}, write the five
successive representatives as
\[
 E=(\hc,\varepsilon),\quad C_s=(u,\hc),\quad U=(p,z),\quad
 J=(-s,\hc-s),\quad w=-E+gh(E+\Gamma U).
\]
Take the convex hull of these and their negatives. Here
\(z=1+p-hp/s\), \(\varepsilon=\Gamma h z/(1+\Gamma p)\),
\(u=1-h^2/(1-\varepsilon)\), and \(g=(\hc+\Gamma p)^{-1}+k\).
Set \(C=h/\varepsilon\) and \(\xi=hk(\varepsilon+\Gamma z)\).
Use the two exact contact equations from the strip model.
For a direct specification write \(C_s=(A_0,b)\) and \(J=(x_J,y_J)\)
in basis \((E,U)\), set \(\vartheta=(y_J-1)/x_J\), and let
\(n=(u-C\hc)^{-1}\). Define
\[
 {\cal S}(q,v)
 =\frac{(A_0v((A_0-b)q-1),\,bq(1+(A_0-b)v))}
        {A_0q+bv-1}.
\]
The contact equations impose \(n=Z-1\) for the radius parameter \(Z\)
and require \({\cal S}(1,n)\) to lie on the ray through \(J\).
These determine the small branch \(p=p(z,C)>0\). The quadratic
equation and the positive square-root choice are in the mathematical
appendix, \supp{proof/sharp/IDENTITY.md}. On this branch \(Z\)
depends only on \(C\).

Write \((X_1,Y_1)={\cal S}(1,n)\), \((X_2,Y_2)={\cal S}(n,1)\)
and define scalar prices
\begin{equation}\label{eq:prices}
 \begin{split}
 V_e&=1+n+\sum_{i=1}^2(Y_i-\vartheta X_i),\\
 W_d&=\frac{2}{A_0+b}
       \left(\sqrt{1+t}+\sqrt{b+\vartheta A_0+t}\right)^2,\qquad
 t=\frac{(A_0-b)(b-\vartheta A_0)}{A_0+b},\\
 W_{\mathrm{alt}}
 &=\frac{2}{1+\nu}
 \left(\sqrt{m-(\nu-1)^2/(\nu+1)}+\sqrt{4\nu/(\nu+1)}\right)^2,\qquad
 m=\frac{A_0}{1-gh},\quad \nu=b+\Gamma ghm .
 \end{split}
\end{equation}
Let \(R=W_d-V_e\) and \(\Delta=W_{\mathrm{alt}}-W_d\).
At \(B\) require \(\xi=0\) and
\[
 \Delta=0,\qquad R_C-R_z\Delta_C/\Delta_z=0.
\]
Let \(\widehat G=R(B)\). At each of \(P,S\) impose
\(\Delta=0\), \(R=\widehat G-\tau_0h^6\) and stationarity of the
corresponding alignment score along this two-equation curve. Finally
equate those two scores. For these last three equations, use the common
forward and adjugate contact values of the two fixed five-row systems
in \supp{proof/sharp/ISOLATION.md} and
\supp{proof/sharp/OPTIMAL.md}. Number source vertices and target sides
from zero in the stated cyclic order (side \(i\) goes from vertex \(i\)
to \(i+1\)). Row \(10e+2i+k\), with \(e,k\in\{0,1\}\) and \(0\le i<5\),
evaluates side \(i\) at vertex \(i+k\) in the forward direction for
\(e=0\) (from \(P\) or \(S\) to \(B\)) and reverse adjugate direction
for \(e=1\) (from \(B\) to \(P\) or \(S\)).
The selected forward and reverse rows are \((2,7;11,16,19)\) for
\(P\) and \((2,7;11,15,18)\) for \(S\). The score of a solution \(M\) is the
product of the two common values divided by \(\det M\). This
specification uses nine equations in \(z_B,C_B,z_P,C_P,\xi_P,z_S,C_S,
\xi_S,\tau_0\).
For orientation, \(\tau_0\simeq0.2640454767\); approximately
\((C_P,\xi_P)=(0.2988524424,7.4915\cdot10^{-9})\) and
\((C_S,\xi_S)=(0.2988524633,7.5280\cdot10^{-9})\).

The exact starting boxes and root certificate are in
\supp{proof/sharp/isolation.json}. An interval Jacobian on a cube of
radius \(10^{-70}\) gives an approximate inverse \(A\) satisfying
\(\|I-AJ\|_\infty<1.77\cdot10^{-53}\). The residual bound proves a
unique fixed point of the Newton map there and a final cube of radius
\(10^{-190}\). The releases satisfy \(\xi_P,\xi_S>0\) and
\(Z_P<Z_B<Z_S\). Write \(\widehat g=\widehat G-\tau_0h^6\) and
use \(r_0\) for the common score until its identification with the
two actual distances. In particular
\[
 \widehat g \simeq 1.60362743492812865\cdot10^{-5},
 \qquad
 \Gfloor=\frac{16036274349}{10^{15}}<\widehat g .
\]
In \eqref{eq:prices} the prices are scalar formulas. Their identification with actual
minima will follow after the global comparison.

\section{From any minimizing enclosure to the signed chart}
\label{sec:entry}

The distance infimum is attained. Bounding inscribed and circumscribed
disks bounds the comparison maps and their inverses on a minimizing
sequence. Thus a linear change gives \(H\subseteq K\subseteq\hc H\)
without changing the problem. A centered trial for \(H\) of \(H\)-cost
\(3+2\sqrt2\) yields \(V(K)\le W(K)\le\hc(3+2\sqrt2)\).
The price for six or more genuine vertices is at least six.
For a triangle the positive barycentric coordinates \(\lambda_i\)
of the origin give \(N_K(q_i)\ge\lambda_i^{-1}-1\), by using
\(-q_i/N_K(q_i)\in K\). Summing gives at least six.

For pentagons, normalize the outward rows to the boundary of
\(H^\circ\). Every intervening polar vertex in a pair of consecutive
rows gives a lower corner price by determinant coefficients. For
offsets \(x,y\in[0,1)\) and integer step \(j=0,1,2,3\), the four
lower prices are
\[
 1,\quad\frac{1-x+y}{1-x+xy},\quad
 \frac{\max(2-x,1+y)}{1-y+xy},\quad\frac{2}{x-y}.
\]
The increments sum to six. A step three gives the needed excess
alone. With at least two steps two, their number exceeds the
number of zero steps by one. Choose two cyclically successive steps
two with no zero step between them. The intervening steps one telescope, using \(L_1-1\ge y-x\) and
\(L_2-1\ge\max(1-x,y)\). With one step two, the four return
steps one contribute at least \(\min(1-y,x)\): minimize the
multi-affine sum of \((1-x_i)x_{i+1}\) over the three intermediate
offsets at binary endpoints. The total \(H\)-price is at least six.
Thus a pentagon costs at least \(6/\hc>\hc(3+2\sqrt2)\).
See \supp{proof/cardinality/CARDINALITY.md} for the full argument.

Compactness of bounded vertex lists now gives a genuine quadrilateral
minimum. Collapse to a triangle is precluded by the cost bound.
Every minimizing line supports \(K\): if one is slack, a corner can
be moved slightly toward a contact on its other incident side, or
toward the origin if both incident sides are slack. This preserves
containment and strictly reduces the price.

The same corner lower bounds give a certified cover of all 44
possible four-row step words. This enters the normalized polar
chart in \supp{proof/ledger/CHART_ENTRY.md}. In coordinates
\((Y,Q)=(y,y-x)\), the four rows there are proportional to
\[
 n_A,\quad m_B,\quad -n_C,\quad -m_D,\qquad
 n_i=Y-iQ,\qquad m_j=Q-jY .
\]
All four coefficients lie in \([-.251,.494]\).
The respective heights \(k_i\) are true supports and lie in
\([b_i,\hc b_i]\) with \(b_i=\max(1,1-i)\).
For rows of different families, put \(D_{ij}=1-ij\) and write the
top and lateral points in these coordinates as
\[
 R(i,j)=\frac{(k_i+i k_j,\ k_j+j k_i)}{D_{ij}},\qquad
 Z(i,j)=(P,-T)=\frac{(k_i-i k_j,\,-k_j+j k_i)}{D_{ij}} .
\]
The actual price is the sum of the gauges at \(R(A,B),R(C,D)\)
and \(Z(A,D),Z(C,B)\). The centered pairs using both signs have
cost \(2(N_K(R(i,j))+N_K(Z(i,j)))\). If \(A=C\) or \(B=D\),
the average of the appropriate two centered costs is precisely
the actual price. Otherwise a two-row cyclic change and central
symmetry allow us to take \(A<C\).

\section{The opposite-order price bound}
\label{sec:order}

The difficult arm is \(A<C,\ D<B\). Interpolate the two support
heights in each row family by \(k_i=v+is\), \(k_j=z+jr\).
By convexity of the support function every interpolated row is
valid. If the respective interval stays in one sign sector, its
heights also satisfy the shell bounds, since \(b_i,b_j\) are affine
there. Only such intervals are used for the opposite-order
certificate.

\paragraph{Bounds used by the certificate.}
Extrapolating the support chord to \(i=0\) gives \(v\le\hc\).
At \(i=1\) the extrapolated height gives
\(v+s\le h_K(n_1)\le\hc\), hence
\(s\le(\hc-b_A)/(1-A)\le h/(1-A)\). The Lipschitz bound
\(|Q|\le\hc\) on the body gives \(s\ge-\hc\). If \(C>0\),
the contact height \(v+Cs\ge1\) gives \(s\ge(1-v)/C\).
The other endpoint yields \(v\ge b_A-As\).
Exchanging \(Y,Q\) gives the bounds for \(z,r\), from \(D,B\).
The interval implementation uses \(v_{\rm hi}=\hc\max(1,1-A_{\rm lo})\)
on a box with \(A\ge A_{\rm lo}\). When \(C_{\rm lo}>0\),
the extra slope lower bound is \((1-v_{\rm hi})/C_{\rm lo}\).
It computes the lower bound on \(v\) from the corners for \(A,s\).

To enclose \(P,T,P+T\) and \(t=P/(P+T)\), write
\(k_i=\lambda b_i\), \(k_j=\mu b_j\) with
\(1\le\lambda,\mu\le\hc\). On a sign sector, each quantity is
linear fractional in each of \(i,j,\lambda,\mu\) with the others
fixed. For \(t\) its denominator after cancellation is
\((1-j)k_i+(1-i)k_j>0\). The other denominator is \(1-ij>0\).
A linear fractional function with positive denominator is monotone
or constant on an interval. Moving one coordinate at a time to
an endpoint gives the corner bounds.

\paragraph{A secant at the two outer rays.}
Choose a support point \(p\) at \(n_C\) realizing the left derivative
of \(i\mapsto h_K(n_i)\) at \(C\). Convexity gives \(-Q_p\ge s\).
On \(n_C=k_C\) the functional \(m_j\) increases with \(Q\), so
the strip inequality \(m_j(p)\ge-k_j\) gives \(T(C,j)\ge-Q_p\).
Since \((1-ij)(T-s)=k_j-jv-s\), the sign of \(T-s\) is independent
of \(i\) and \(T\ge s\) on the rectangle. Exchanging the row
families and using a support point at \(m_B\) gives \(P\ge r\).
Differentiating \(P+iT=k_i,\ T+jP=k_j\) shows that the lateral
slope \(t=P/(P+T)\) decreases in \(i\) and increases in \(j\).
Its minimum and maximum occur at \((C,D)\) and \((A,B)\).
Let \(F=c_1P+c_2T\) be the gauge secant through these extreme rays.
For \(P,T>0\), the shell and convex extrapolation to the coordinate
axes imply \(c_i\le1\) and
\[
 c_1\ge1-\gamma(1+T/P),\qquad c_2\ge1-\gamma(1+P/T),
 \qquad \gamma=1-\hc^{-1}.
\]
The mixed derivative of this linear price is
\[
 F_{ij}=\frac{(c_2-i c_1)(T-s)+(c_1-j c_2)(P-r)}{D_{ij}^{\,2}}.
\]
When the interval tests give a positive lower bound \(\kappa\)
for \(F_{ij}\), its integral yields a saving of at least
\(\kappa u_1 v_1\), where \(u_1=C-A\) and \(v_1=B-D\).

It remains to pay the secant excess at the two original lateral rays.
The function \(N_K(1,t)\) in physical coordinates is convex and
lies in \([\hc^{-1},1]\) for \(0\le t\le1\).
Within a closed interval \([l_-,l_+]\subset(0,1)\) the subgradient
span is at most
\(\eta=\gamma(1/l_-+1/(1-l_+))\).
For the two actual extremal slopes \(t_-<t_+\), choose
\([l_-,l_+]\) to contain \([t_-,t_+]\). The chord excess at \(t\)
is bounded by
\[
 \eta\,\frac{(t-t_-)(t_+-t)}{t_+-t_-}.
\]
This is the difference of the right and left divided differences
multiplied by the two interpolation weights times \(t_+-t_-\).
At each original corner the distances to the two extremal slopes
are bounded, in either order, by \(L_i u_1,L_j v_1\), with
\[
 L_i\ \ge\ \sup_{[A,C]\times[D,B]}
            \frac{(T-s)k_j}{D_{ij}(P+T)^2},\qquad
 L_j\ \ge\ \sup_{[A,C]\times[D,B]}
            \frac{(P-r)k_i}{D_{ij}(P+T)^2}.
\]
These bounds come from differentiating the slope.
Since \(2ab/(a+b)\le\sqrt{ab}\) for \(a,b\ge0\), summing both
excesses gives at most
\(L\sqrt{u_1 v_1}\), where \(L^2=\eta^2 x_+^2 L_iL_j\) and
\(x_+\) bounds \(P+T\) at both original lateral corners. Comparing the two centered trials from the
original top corners therefore gives
\begin{equation}\label{eq:endpoint}
  G(K)\le L\sqrt{u_1 v_1}-\kappa u_1 v_1 .
\end{equation}

\paragraph{A trial through the top midpoint.}
Use the basis of virtual intersections
\(X=(v,-s)\), \(Y'=(-r,z)\), with \(J_0=vz-rs>0\).
In this basis the pairs of valid normalized strips have rows
\((1,-a_i),(-b_i,1)\) for \(i=1,2\), with \(a_1<a_2\) and
\(b_2<b_1\). In the next formulas assume \(|a_i|,|b_i|<1\).
Write \(D'_{ij}=1-a_i b_j\) and
\[
 x_i=\frac{1+a_i}{D'_{ii}},\quad y_i=\frac{1+b_i}{D'_{ii}},\quad
 X_\Sigma=x_1+x_2,\quad Y_\Sigma=y_1+y_2 .
\]
The midpoint of the top corners lies on the two normalized strips
with coefficients \((X_\Sigma-2)/Y_\Sigma\) and
\((Y_\Sigma-2)/X_\Sigma\). Both coefficients are positive-weight
averages of the original coefficients in their family, with weights
\(y_i\) and \(x_i\), respectively. Thus the strips are valid, and
convexity bounds twice the top midpoint gauge by the original top
prices.

Write \(Z_*\) for the midpoint trial's lateral corner and
\(\overline Z\) for the average of the original lateral corners.
For a normer \(f\) at \(Z_*\), put \(F_X=f(X)\), \(F_Y=f(-Y')\),
\(\mathcal D=\prod_{i,j}D'_{ij}\), and
\[
 J_s=(1+a_1a_2)(b_1+b_2)-(1+b_1b_2)(a_1+a_2).
\]
The exact price difference is
\begin{equation}\label{eq:midpoint}
 2f(Z_*-\overline Z)=
 \frac{(a_2-a_1)(b_1-b_2)J_s
       [(Y_\Sigma-1)F_Y-(X_\Sigma-1)F_X]}
      {\mathcal D(X_\Sigma+Y_\Sigma-2)}.
\end{equation}
For the identity, let \(c,e\) be the positive coefficients of a
lateral in the frame \(X,-Y'\). Its equations are \(c+ae=1\)
and \(bc+e=1\). Subtract the equations at the averaged lateral
from those of the trial. The two residuals at the averaged lateral
use the differences between the top weights and the lateral weights.
The first residual equals
\((a_2-a_1)(b_1-b_2)J_s/(2\mathcal D Y_\Sigma)\)
and the second is the negative of the same numerator divided by
\(2\mathcal D X_\Sigma\).
These follow by subtracting
\((1-b^2)/((1-a_1b)(1-a_2b))\) at \(b_1,b_2\) and the
exchanged expression at \(a_1,a_2\).
Solving the two residual equations gives \eqref{eq:midpoint}.

Since \(N_K(Z_*)-N_K(\overline Z)\le f(Z_*-\overline Z)\)
and twice \(N_K(\overline Z)\) is bounded by the sum of original
lateral prices, \eqref{eq:midpoint} gives a second upper bound for
the centering gap. Use
\[
 a_2-a_1=\frac{J_0u_1}{k_A k_C},\qquad
 b_1-b_2=\frac{J_0 v_1}{k_D k_B}
\]
to bound it by \(M u_1 v_1\), for an outward interval value of \(M\).
In particular both trial bounds depend on \(u_1 v_1\).
If \(M\le\kappa\), their minimum is at most
\(L^2 M/(\kappa+M)^2\) by optimizing over
\(\sqrt{u_1 v_1}\ge0\). Otherwise \eqref{eq:endpoint} alone gives
\(L^2/(4\kappa)\). A direct bound on \(u_1 v_1\) also applies to the
midpoint estimate. These tests make no choice of a lateral gauge
facet at either original corner.

\section{Certificate coverage and the price model}
\label{sec:model}

The whole chart begins with all sixteen closed sign products. The
finite checks use lower prices and actual one-sided contact
variations in both families, with max or min over the directionally
active normers as required. In the same-order arm \(A<C,\ B<D\),
the lateral corners do furnish a secant upper bound on their cone.
The remaining same-order price checks use this secant and the
midpoint identity of the mathematical appendix
(\supp{proof/extension/PROOF.md}). A mixed leaf uses
both arm tests. The opposite-order checks of Section~\ref{sec:order}
exclude 23 pure leaves and the opposite-order portions of 26 mixed
leaves, with margin over \(6.83\cdot10^{-8}\) below \(\Gfloor\).
No use is made of the opposite-order test across a support knot.
The complete tree has 11,333 terminal leaves and zero unresolved
boxes. Its entry, covering and transfer arguments are in
\supp{proof/ledger/FULL_CHART.md}, \supp{proof/bridge/DIRECT_PROOF.md}
(Sections 1--3) and the repaired certificate in \supp{repair/}. Its reader checks the order filters, closed splits and
surviving transfers using the generator's price kernel. A second
reader recomputes the order-dependent cuts with a separately written
kernel. The 656 inputs to the common-ray screen and both reflected
plans for each input agree with those used by the subsequent proof. The radial and height contractors
therefore apply at their original sharp domains.

We summarize the geometric and analytic steps here. The accompanying
mathematical appendix gives the explicit interval expressions,
derivations and checkable domains in the corresponding proof notes.

\emph{Vertex recovery (the geometric crux).} After reflection and the
screening estimates, the hypotheses of the vertex-recovery lemma in
\supp{proof/bridge/WIDE_VERTICES.md} apply for \(G(K)\ge G_*\): the actual tangent minimum
has rows proportional to \(n_A,m_B,-n_C,-m_D\), with near parameters in
\([-0.0094,0.060]\) and far parameters in \([0.233,0.352]\).
In its notation the virtual intersections are
\(X=(v+s,v)\), \(Y=(-z-r,-r)\), and the lateral secant is
\(f(x,y)=(1-\alpha)x+(\alpha-\beta)y\), with \(F=1-f(-Y)\).
The screened bounds are \(v,z\le\hc+0.00002\),
\(s\le-0.017\), \(\beta>0.008\), \(F<0.007\).
The lemma uses exactly ten extreme points: it concludes that the
positive radial corners are \(R_1=kU,R_2=nU\) for a common vertex \(U\)
and \(k,n\ge1\), and that \(Y\) itself is a vertex. The midpoint-strip support deficit can be converted
into a cheaper centered enclosure by tilting one normalized row
while preserving its top corner. The shell bounds the tilt on both
coordinates jointly. Hence the two mean rows have contacts near
their virtual intersections. These two distinct antipodal pairs
and the pairs forced by a sum functional and by the lateral secant
leave one pair. Both coordinate supports near the upper hexagon
corner must be carried by that pair. One-sided variations then
supply a normer with two positive components at each top corner,
so both radial corners belong to the ray through the same physical
vertex. A further valid tilt forces the second virtual intersection
to be an actual vertex. The two closed slab contractions, followed
by the stronger hexagon-corner support bound, give one ten-parameter
product for the gap comparison. The proofs are in
\supp{proof/bridge/WIDE_VERTICES.md}, \supp{proof/bridge/WIDE.md}
and \supp{proof/narrow/NARROW.md}.

\emph{Price inequalities and reference equality.}
For the actual minimizing quadrilateral on this product, write \(R\)
for the optimized radial gap bound and \(T\) for a second centered
gap bound. At zero slack these are the two scalar gap formulas from \eqref{eq:prices}. With \(\sigma=R-G(K)\) and signed slack \(d_v\), a cap tilt
at the optimized radius gives
\(\sigma\ge0.20(-d_v)_+\). The sign matters because one support
intersection may be virtual. A weighted sum \(R+m(T-R)\) has
stationary gradient at the isolated reference. One chooses \(m\)
from the exact zero-release tie and adjusts it affinely in the two
free parameters. The negative two-variable Hessian on the zero-slack
slice gives quadratic loss. The other derivatives give strict
linear losses in the nonnegative slacks. The cap saving pays for
the single adverse signed derivative. It follows that
\(G(K)\le\widehat G\), with equality forcing the reference shape.
Below \(\Gfloor\) the inequality is automatic. The differentiation
and the recovery of all physical vertices from these losses are in
\supp{proof/sharp/PROOF.md} and \supp{proof/sharp/VERTICES.md}.

\section{Displacement, equality and stability}
\label{sec:disp}

For \(G(K)\ge\widehat g\) the price estimates control all actual
vertex errors. Retain the lateral outer slack for bodies in the
closed ball. For fixed normal \(C\) and release \(\xi\), solve the
model tie for the remaining shape parameter \(z\), and write
\(A(C,\xi)\) for the resulting polygon. Put \(L(C,\xi)=R(A(C,\xi))\)
and \(b=L(C,\xi)-G(K)\).
The price derivatives bound \(b\) from below by a positive weighted
sum of the errors, including \(\sigma/2\). A normalized support
derivative sees a convex combination of the two incident normalized
edge rows at a maximizing vertex. Thus along the connecting
coordinate segment, a constant matrix flow gives uniform control of
the logarithmic support derivative even at ties. The derivative
bounds give
\[
 \dd(K,A(C,\xi))\le1+12300 b .
\]
On the model family \(L\) is strictly decreasing in \(\xi\).
There is a unique \(\xi_*(C)\ge\xi\) such that
\(L(C,\xi_*)=\widehat g\).
A second derivative in \(C\) at zero release and the exact stationary
point show \(|C-C_B|<1.368\cdot10^{-7}\).
The saturated comparison is therefore on a fixed closed \(C\)-range.

\paragraph{The saturated comparison and maps at the roots.}
In the two central intervals the five contact equations give
feasible maps for the entire interval. Their scores have second
derivative at most \(-290000\). Exact stationarity marks \(P,S\)
and there the score is \(r_0\).
On the other 58 closed intervals, interpolate feasible endpoint
maps and their factors. Bounds on second derivatives of the forward
and adjugate residuals give a strict margin below \(r_0\) throughout.
At each root an all-map lower bound is also needed. Disjoint vertex
caps reduce any competing map to a neighborhood of the identity up
to sign. The five exact active rows and positive cofactors imply
that the determinant of the map displacement is nonnegative.
A separate bound on the small determinant in the least constrained
direction then reduces the possibility of displacement to
\(|t|\le4t^2\) with \(|t|<10^{-6}\), so the displacement is zero.
This also proves uniqueness up to sign in the forward normalization.
The comparison certificates are in
\supp{proof/sharp/SATURATION.md}, \supp{proof/sharp/ALIGN.md} and
\supp{proof/sharp/OPTIMAL.md}.

\paragraph{Strict loss away from saturation.}
For \(a=\xi/\xi_*(C)\) when \(\xi_*(C)>0\), interpolate the
comparison at zero release and the saturated comparison, then
multiply the resulting bound by \(1+12300b\). The zero-release
estimate and \(b\le L(C,\xi)-\widehat g\) combine as follows.
For \(x=|C-C_B|\), put \(b_0=L(C,0)-\widehat g\).
The zero-release displacement excess is at most \(0.02643x\), while
\(b_0\le6.004\cdot10^{-14}-3.21x^2\).
The bound \(0.02643x+13000(6.004\cdot10^{-14}-3.21x^2)\)
is increasing on \(0\le x\le1.368\cdot10^{-7}\) and is below
\(3.62\cdot10^{-9}\) at the right endpoint.
The factor 13000 accounts for the multiplication and
\(b\le(8.1/7.8)(1-a)b_0\). With the interpolation error at most
\(2\cdot10^{-12}a(1-a)\), this gives
\begin{equation}\label{eq:loss}
 r_0-\dd(K,B)
 \ge (1-a)\,8.7\cdot10^{-11}
      +a\bigl(r_0-\dd(A(C,\xi_*),B)\bigr).
\end{equation}
If \(\xi_*=0\), the zero-release estimate already gives deficit
larger than \(8.7\cdot10^{-11}\).
For equality in the displacement bound one needs \(a=1\).
Then \(0\le b\le L(C,\xi_*)-\widehat g=0\), all vertex errors
vanish, and the saturated comparison leaves precisely \(P,S\).
The gap equals \(\widehat g\).
The detailed feasibility and interpolation bounds appear in
\supp{proof/sharp/COMPARISON.md}.

\paragraph{Actual index values and attainment.}
At each root, the centered polar square is cut by the gauge-switch
lines. The determinant-weighted difference between its cost and
the proposed lower price is bilinear on each cell. Its minimum is
represented on the boundary. Bernstein bounds and the two scalar
creases give \(W\ge\min(W_d,W_{\mathrm{alt}})=W_d\).
For the unrestricted trial, let \(\mathcal N(v,w)\) be the linear row
taking value one at both of two independent points. The four rows,
at height one, are
\[
 \mathcal N(E,C_s),\quad\mathcal N(U,C_s),\quad
 -(1,-C),\quad-\mathcal N(U,nC_s).
\]
They enclose the root and give \(V\le V_e\), as checked in
\supp{proof/sharp/TRIAL.md}. Exact hexagon contacts and a six-row all-map
argument establish \(\dd(X,H)=\hc\) for \(X=B,P,S\).
Consequently \(G(B)\ge\widehat G\) and \(G(P),G(S)\ge\widehat g\)
before identifying any of their actual prices. The global gap bound
forces equality at \(B\). The two exact comparison distances and
the displacement equality argument force equality at \(P,S\).
The two price inequalities therefore become equalities separately.
This proves \(g_0=\widehat g\) without assuming earlier
contact-arc extremality. See \supp{proof/center/CENTER.md},
\supp{proof/sharp/TRIAL.md} and \supp{proof/hexmetric/PROOF.md}.

\paragraph{Quantitative conclusion.}
For \(e\le10^{-13}\), \eqref{eq:loss} gives
\(1-a\le e/(8.7\cdot10^{-11})\) and \(a>.998\).
The strictly suboptimal complementary intervals then cannot contain
\(C\). The curvature estimate on either central interval yields
\(|C-C_X|\le .00263\sqrt e\) for the corresponding \(X=P,S\).
In that interval three distance factors compare the actual body
to its model, the model to its saturation, and the saturation to \(X\):
\[
 \begin{gathered}
  1+12300(8.1/7.8)(1-a)\,6.004\cdot10^{-14},\\
  (1+2.02\cdot10^{-8}(1-a))^2,\qquad
  (1+.748\cdot .00263\sqrt e)^2 .
 \end{gathered}
\]
The last two use convexity and the common hexagon inclusion.
The product minus one is bounded by \(0.0042\sqrt e\). One may
check this by setting \(t=\sqrt e\), bounding
\(1-a\le t(3.163\cdot10^{-7})/(8.7\cdot10^{-11})\), and
evaluating the resulting ratio at the upper endpoint for \(t\).
At \(e=0\) the equality statement gives the bound directly.

A five-row separation certificate gives
\(\dd(P,S)>1+5.45\cdot10^{-10}\). By the multiplicative triangle
inequality the two stated closed neighborhoods are disjoint and
the corresponding root is the nearer winner in each one. For
\(e>10^{-13}\) the claimed local deficit inequality follows from
the radius alone. The separation and final constant calculations
are given in \supp{proof/sharp/STABILITY.md}.
This completes Theorem~\ref{thm:main}.

\input{extensions}

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
The equality, topology and stability conclusions use the fixed value \(h=1/128\)
and exactly ten extreme points. They give sufficient radii and a
sufficient stability constant. Whether these numerical stability
bounds are optimal, or hold on a moving range of \(h\), is open.

\paragraph{Research standard, status and verification.}
The AI Assisted Mathematical Research Public Release Standard
(AIM-R), v2.6 editorial edition 2 \cite{BarritzAIMR}, is the
author's own research and verification protocol. The exposition follows
the organization and readability guide \cite{BarritzReadability}.
Theorem~\ref{thm:main} and the additional results in Sections~\ref{sec:topology}--\ref{sec:obstruction} are provisional. Theorem~\ref{thm:topology} uses the original comparison and the separate five-chart argument. Claude's final-cycle review of the 21 December Version 0.6 draft and
Claude's fresh-context exposition audit of the earlier 22 December draft
both supported the theorems at their provisional scope. A focused follow-up
confirmed closure of their required corrections. The indexed proof and
verification report distinguish the angular coverage, exact price
and distance identities, and quantitative estimate, and state which
checks were executed. Verification uses written geometry and outward
rational interval checks.

\paragraph{AI assistance and actual human assessment.}
ChatGPT and Codex assisted with proof development, computation and
writing. Claude (Anthropic) contributed component arguments and provided adversarial and final-cycle review, including checks of the repaired angular reduction. ChatGPT also contributed component arguments. The author set the research problem, directed the investigation and retains responsibility. Qualified human mathematical examination and the extent of the author's technical examination are undocumented. The support report records the scope of review and verification.

\paragraph{Tools and computational resources.}
The reproducibility files use the Python standard library with
exact rational or outward-rounded integer and decimal arithmetic. Some inherited localization checks also use SymPy and a C++20 solver, with the runtime and commands specified in the support archive.

\paragraph{Reproducibility and supporting material.}
The companion support archive contains the mathematical
appendix, exact inputs, certificates, source and commands.
The verification summary and claim map are in
\supp{report/VERIFICATION.md}.

\paragraph{Reuse and declarations.}
Original material is released under CC0 1.0 Universal. Cited works retain their applicable rights. The support archive identifies the provenance of the verification material and source editions.

\paragraph{Comments and Corrections.}
Comments, questions and suggested corrections are welcome. Please use the feedback form at \url{https://tally.so/r/XxVr7O}
and include the edition and statement concerned.

\end{document}

%% file: extensions.tex
\section{The space of high-gap decagons}\label{sec:topology}

Equip the space of linear orbits of symmetric convex bodies with the
metric \(\log\dd\). In the following sets only bodies with exactly ten
extreme points are admitted. Set
\[
 {\cal X}_t=\{[K]:\dd(K,H)=d_*,\ G(K)\ge t\},\qquad
 {\cal L}_t=\{[K]\in{\cal X}_t:G(K)=t\}.
\]
\begin{theorem}\label{thm:topology}
There is a homeomorphism \(F:\overline{\mathbb B}^{\,5}\longrightarrow
{\cal X}_{g_0}\) with \(F(0)=[B]\) and
\[
 G(F(x))=G(B)-(G(B)-g_0)\|x\|^2.
\]
In particular \({\cal L}_t\cong S^4\) and
\({\cal X}_t\cong\overline{\mathbb B}^{\,5}\) for every
\(g_0\le t<G(B)\), and \({\cal L}_{G(B)}=\{[B]\}\).
\end{theorem}

The new baseline input is the compared-component argument developed
before the global angular reduction of \cite{BarritzGlobal}. Its
computer-assisted geometric ingredients are the five-chart entry,
the actual indices on those charts, and the transverse inverse and
loss estimates. We specify the coordinate construction and its
coverage here. The detailed proof and certificate are indexed in
\supp{extensions/A08/global/COMPONENT.md}; the earlier incidence,
metric and intrinsic localization proofs are indexed under
\supp{extensions/A06} and \supp{extensions/A07}.

\paragraph{Five charts.}
Use \(q=(-1,0)\), \(d=d_*=1+h\), \(u=1+p-hp/s\), and the ordered
half-list
\[
 E=(e,v),\quad
 C_s=\left(1-\frac{(e-1)(c-1)}{1-v}+\eta,c\right),\quad
 U=(p,u),\quad J=(-s,d-s),\quad w .
\]
The body is the convex hull of this list and its negatives. Put
\(D=E+\Gamma U\). For \(a,b\ge0\) use the five specifications
\[
\begin{array}{c|c|c|c}
 & (e,c,\eta)& v/u &w\\ \hline
{\rm ordinary\ E}&(d-b,d,0)&\Gamma(e-1)/(1+\Gamma p)&q+aD\\
{\rm ordinary\ C}&(d,d-b,0)&\Gamma h/(1+\Gamma p)&q+aD\\
{\rm opposite\ E}&(d-b,d,0)&\Gamma h/(1+\Gamma p)&q+a(q-J)\\
{\rm opposite\ EC}&(d,d,b)&\Gamma h/(1+\Gamma p)&q+a(q-J)\\
{\rm locked}&(d,d-a,b)&\Gamma h/(1+\Gamma p)&q
\end{array}
\]
The raw coordinate radii for \((\Gamma,s,p,a,b)\) about the reference
are \(2\cdot10^{-6},2\cdot10^{-7},2\cdot10^{-8},10^{-8},10^{-8}\).
The support checks verify true extremality, both inclusions and exact
distance throughout each rectangle. The EC inner determinant at
\((1,1)\) is \(\eta(1-v)\), and \(UJ\) contains \((0,1)\).
The split-edge determinants use the indicated nonnegative release
and a strictly positive factor. The remaining facet tests are
strict. Contact circuits and inherited metric localization exclude a
better normalization, and the normalizer is unique up to hexagon
symmetry. The direct matched-facet comparison from the raw boxes to
\(B\) has excess below \(4.287\cdot10^{-8}\).
Conversely every exact-shell high-gap body with \(\dd(K,B)\le r_0\)
enters these rectangles, including their faces. The latter statement
uses the intrinsic five-chart theorem and uniform graph budget bounds.

\paragraph{Actual indices and signed losses.}
Let \(W_0,W_1\) be the optimized centered trials on their pinned
creases. The family-wide centered certificate exhausts the fifteen
unordered pairs of five polar edges, including their ends.
For polar strip rows \(u_1,u_2\), ordered with
\(D_u=\det(u_1,u_2)>0\), the cost is
\[
 \frac{2\bigl(\max_n\det(n,u_2-u_1)+
                   \max_n\det(n,u_2+u_1)\bigr)}{D_u},
\]
where \(n\) ranges over the actual unit-height facets. On each fixed
maximizing cell the cleared difference from the smaller trial is
bilinear. Its minimum is attained on the boundary, including the
affine and constant cases. On a boundary segment the difference is
quadratic, checked at both ends and its possible interior minimum.
Singular determinant faces have nonnegative numerator. The two
special creases instead use exact scalar minima. These checks give
\(W=\min(W_0,W_1)\) across the whole raw family.

For the unrestricted graph let \(t_B,t_C\) denote the two radial
walls and put \(L=t_B-t_C\), \(L_b=|L|\). Graph AB applies for
\(L\ge0\), AC for \(L\le0\). Write \(V_b\) for its genuine trial
cost, \(A=W_1-W_0\), \(F_b=W_0-V_b\) and
\(\phi=F_b+\min(0,A)\).
Feasibility gives \(G\ge\phi\). For a high-gap body in these boxes the
actual-minimizer fan and wall theorem identifies this graph for
every minimizing lift. Thus
\[
 \{G\ge g_0\}=\{\phi\ge g_0\},\qquad G=\phi\quad\hbox{on this set}.
 \tag{H}
\]
The proof uses actual minimizing enclosures. The complete minimizing-angle
localization for high-gap exact-shell bodies with
\(\dd(K,B)\le1+2\cdot10^{-7}\) is in
\supp{a07/ownership/INTRINSIC_ANNULUS.md} of the prepared A08 capsule
under \supp{extensions/A08/capsule/work/}. Its largest angular
certificate uses 24 closed slices and 18,035,601 nodes, leaving no
unresolved boxes. The wall and gauge calculations are in
\supp{a07/ownership/PRISM.md} and \supp{a07/physical/PROOF.md}
in the same capsule. The component proof gives the graph row formulas
and the polar pricing and ownership tests needed for (H).

\paragraph{Radial coordinate and the transverse inverse.}
Use the common radial parameter \(g=v/(hu-vp)\).
On ordinary E, \(\Gamma=gh/(h-b-gpb)\); on the other charts
\(\Gamma=g\). Work on \(|g-\Gamma_B|\le1.85\cdot10^{-6}\), with
\(b\le1.5\cdot10^{-10}\) on ordinary E. The entry and inverse
certificates fit inside these boxes. At zero release the equal-wall
and centered equal-price equations select the continuous analytic
radial solution \((s_r(g),p_r(g))\). Its gap \(\phi_r\) is strictly
concave, stationary at \(B\), with two exact roots \(g_-<g_+\) at
level \(g_0\). Throughout the verified interval
\(\phi_r(g)-g_0<H_*=6.1\cdot10^{-14}\).

In a choice of sign of \(A,L\) and physical chart put
\(y=(|A|,L_b,a,b)\ge0\). The interval certificate shows that
\(J=\partial_{s,p}(A,L_b)\) stays nonsingular, also for any
integrated rows along a straight physical-coordinate segment.
Solve
\[
 \partial_{s,p}F_b+\lambda\partial_{s,p}A+
                    \mu\partial_{s,p}L_b=0,\qquad
 \ell_j=-(\partial_jF_b+\lambda\partial_j A+
                    \mu\partial_jL_b),\quad j=a,b .
\]
The pointwise and integrated row checks give
\(0<\lambda<1,\ \mu,\ell_a,\ell_b>0\).
Choose the verified positive lower weights
\(\mathbf w\) for \((\min(\lambda,1-\lambda),\mu,\ell_a,\ell_b)\),
separately on each of the twenty sectors. At fixed \(g\) the outgoing
gap derivative is at most \(-\mathbf w\cdot y'\) for \(y'\ge0\).

For \(y\ge0\) with \(\mathbf w\cdot y\le H_*\), continue the inverse
for \(s,p\) on the straight segment in \(y\) from zero. A row
\((m_1,m_2)\) of \(J^{-1}\) bounds its total coordinate change by
\[
 H_*\max\left\{
 \frac{|m_1|}{w_1},\frac{|m_2|}{w_2},
 \frac{|m_1 A_a+m_2(L_b)_a|}{w_3},
 \frac{|m_1 A_b+m_2(L_b)_b|}{w_4}\right\},
\]
using upper bounds on the whole rectangle. The bounds plus radial
motion remain strictly inside the rectangle, as do \(a,b\). At any
limiting point the implicit-function theorem therefore continues
the inverse. Invertibility of the integrated Jacobian proves
uniqueness for two solutions at the same \(g,y\), and continuity on
the closed simplex.

For an arbitrary compared high-gap body, apply the integrated
multiplier identity along the straight physical-coordinate segment
from its radial center, holding the selected smooth graph
continuation fixed. The signs are needed only at the actual endpoint,
giving
\[
 g_0\le \phi(K)\le\phi_r(g)-\mathbf w\cdot y.
 \tag{I}
\]
Consequently it enters the inverse domain, with \(g_-\le g\le g_+\),
and at either endpoint \(y=0\).

\paragraph{Gluing and proof of Theorem~\ref{thm:topology}.}
Use the four coordinates \((A,L,z)\) with \(z\in\mathbb R^2\).
Take \(z_0=(1,0), z_1=(1,1), z_2=(0,1), z_3=(-1,0), z_4=(0,-1)\).
The ordinary E, opposite E, opposite EC, locked and ordinary C
charts assign respectively
\[
 z=a z_0+b z_1,\quad a z_2+b z_1,\quad
 a z_2+b z_3,\quad a z_4+b z_3,\quad a z_0+b z_4 .
\]
These five cones tile the plane. The vertex formulas on the shared
rays agree at the same \(g,s,p\), using the conversion of
\(\Gamma\) on the E seam. The sign walls \(A=0,L=0\) also agree.
The physical slacks and \(w_x+1\) recover the sector and releases,
and the vertices recover \(g,s,p\). All ten nonscalar hexagon
actions are excluded by disjoint vertex boxes. Thus the quotient
has exactly these identifications.

Fix \(t\in[g_0,G(B))\). Strict concavity supplies two continuous
radial endpoints \(g_-(t)<g_B<g_+(t)\) at level \(t\), with
\(\phi_r(g)>t\) between them. At each interior \(g\) and each
unit transverse direction \(v_0\in S^3\) the strict loss gives one
positive radius \(T(t,g,v_0)\) attaining \(\phi=t\), before the
weighted simplex boundary. The radius is continuous by uniqueness,
continuity and the finite closed-sector pasting lemma. It tends
uniformly to zero at either endpoint by (I), since the finitely
many positive weight systems have a common positive lower bound on
unit rays.

Every constructed high-gap point is in the compared set by the
direct intrinsic sandwich and the annulus theorem. Theorem
\ref{thm:main} now places \emph{every} exact-shell high-gap body
in the compared set. This removes the locality restriction of the
original component theorem. Use the latitude of \(S^4\) to choose
\(g\) linearly between its two endpoints, and use its \(S^3\)
direction to select the transverse radius. Collapse each end
latitude to its radial point. The resulting level is the suspension
of \(S^3\). Set \(t=G(B)-(G(B)-g_0)r^2\) for \(0<r\le1\),
extending by \(B\) at \(r=0\). The endpoints tend to \(g_B\), and
(I) makes the transverse coordinates tend uniformly to zero.
We obtain a continuous bijection of the closed five-ball with the
entire high-gap space. Compactness and the Hausdorff quotient
metric make it a homeomorphism, proving the theorem.

\paragraph{Explicit off-arc families.}
Let the starred controls be the exact rational centers indexed
in the A07 fiber certificate. In each of the five charts take
\[
 |\Gamma-\Gamma_*|\le10^{-13},\quad |p-p_*|\le3\cdot10^{-16},
 \qquad 0\le a,b\le5\cdot10^{-16}.
\]
For every fixed tuple of these controls there is a genuine exact-shell
body at the actual switch gap in \emph{each} bracket
\[
 -10^{-9}<s-s_*<-1.4\cdot10^{-13},\qquad
 1.4\cdot10^{-13}<s-s_*<5\cdot10^{-12}.
\]
The respective displacement excesses are below \(3.217\cdot10^{-11}\)
and \(1.609\cdot10^{-13}\). The inner-endpoint surplus is certified
by actual-index multiplicative continuity and the positive
reference surplus. At each outer endpoint a feasible centered
trial, complete tangent lower search and uniform transfer give the
strict opposite sign. Intermediate value yields the roots.
The exact-metric and frame separation proofs give distinct orbits
for distinct controls within a chart. With both releases positive,
one of the original arc contact axes is lost; the common
zero-release face is also off the original arc by its split
contact and endpoint separation. No uniqueness or smooth root
selection is asserted. These quantitative fibers are checked in
\supp{extensions/A07/comparison/PROOF.md}.

A separate wider radial corridor candidate (A09) takes
\(a=b=0,\ 5/2\le g\le9/2,\ 13/25\le s\le17/25,\ 
1/500\le p\le13/2500\). In basis \((E,U)\), put
\(C_s=(\alpha,\gamma)\) and \(J=(x,y)\). Its equations are
\[
 (Z-1)(g\alpha-\gamma)=g,\qquad
 (y\alpha-x\gamma)[1+(\alpha-\gamma)(Z-1)]=y\alpha Z,
\]
with equality of the two centered radical prices. The supplied
A09 proof uses 37 contraction boxes and a uniform mean-Jacobian
test to report a unique analytic root per \(g\), strictly increasing
\(p(g)\), and precisely the two radial switch-budget solutions in
this corridor. The final-cycle reviewer replayed the complete supplied corridor
calculations, including the 37 contraction boxes, the uniqueness
checks and all outer, middle and inner checks. The review did not
rederive every estimate. This provisional extension is separate from
Theorem~\ref{thm:topology}.

\section{Simultaneous support and polar realization}\label{sec:realization}

This reduction is useful when individual stationary normers satisfy
separate inequalities but cannot belong to a common symmetric
decagon. Fix \(H\subseteq dH\), given rows \(n_i\) with positive
heights \(h_i\), contact points \(p_i\) with \(n_i\cdot p_i=h_i\),
consecutive support intersections \(q_j\ne0\), and proposed normers
\(w_j\). Put \(c_j=w_j\cdot q_j\) and \(r_j=q_j/c_j\) if all
\(c_j>0\). Write \(S(n,h)=\{x:|n\cdot x|\le h\}\) and set
\[
 I=\conv(V(H)\cup\{\pm p_i,\pm r_j:0\le i,j<4\}),\qquad
 O=dH\cap\bigcap_i S(n_i,h_i)\cap\bigcap_j S(w_j,1).
\]
\begin{theorem}\label{thm:common}
There exists a symmetric convex body \(K\) satisfying
\(H\subseteq K\subseteq dH\), the prescribed contact points and
support heights, and \(w_j\in K^\circ\) with \(N_K(q_j)=c_j\),
if and only if every \(c_j>0\) and \(I\subseteq O\). In that event
the realizing bodies are precisely the symmetric convex bodies
between \(I,O\). For the present hexagon and four contacts and
normers this is a list of 121 scalar inequalities.
\end{theorem}
\begin{proof}
If \(K\) realizes the data, its radial contact at \(q_j\) is \(r_j\).
Convexity and symmetry give \(I\subseteq K\); its support and
polar constraints give \(K\subseteq O\).
Conversely, for a symmetric body between \(I,O\) the point
\(p_i\) attains the support height and the polar constraint gives
\(N_K(q_j)\ge c_j\). Since \(q_j/c_j\in K\), the opposite
inequality holds. The 121 inequalities are the absolute dot
products of eleven representative generators against eleven strips.
\end{proof}

The resulting order interval allows an exact vertex-count test.
The greedy tangent method for minimal nested polygons is classical
\cite{AggarwalNested}. Central symmetry reduces the decision to a
half-turn. Parametrize the boundary of \(O\) by successive edge
intervals of unit parameter length, and let \(N\) be its even number
of strict vertices. Thus \(x(u+N/2)=-x(u)\). Define \(g(u)\) as the
furthest endpoint ahead of \(u\) by less than a half-turn whose
directed chord from \(x(u)\) has \(I\) in its closed left half-plane.

\begin{proposition}\label{prop:greedy}
A symmetric polygon between symmetric convex polygons \(I\subseteq O\)
with \(0\in\operatorname{int}I\) exists with at most \(2m\) extreme
points if and only if there is \(u\) with \(g^m(u)\ge u+N/2\).
For rational input this is a finite exact decision. If such a
polygon exists, one with exactly \(2m\) extreme points exists
unless \(I=O\) itself has fewer than \(2m\).
\end{proposition}
\begin{proof}
The directions from \(x(u)\) to advancing boundary points of \(O\)
rotate monotonically inside its tangent cone. The admissible
endpoints form an initial closed arc; the fact that zero is strictly
inside \(I\) gives an upper bound strictly before the antipode.
If \(u\le u'\le g(u)\), convexity of \(O\) and the cyclic order of
the three endpoints imply that the left cap of the old chord lies
in the left half-plane of the chord from \(x(u')\) to \(x(g(u))\).
This includes collinear boundary segments. Hence \(g\) is
nondecreasing and \(g(u+N/2)=g(u)+N/2\).

If a nested symmetric polygon exists, project its vertex pairs
along their rays from zero to \(\partial O\). Their hull contains
the old vertices because it contains zero. Delete collinear
nonextreme points, leaving a nested symmetric half-list. Adjacent
chords are admissible. By monotonicity each greedy endpoint reaches
at least as far as the corresponding half-list vertex. Conversely
if \(g^m(u)\ge u+N/2\), take the greedy vertices until the antipodal
start is reached or passed and replace the last endpoint by
the antipode. This last chord remains admissible by the initial-arc
property. The first half-list and its negatives enclose \(I\) and
lie in \(O\).

For rational polygons the last admissible endpoint on each open
piece is projection through a vertex of \(I\), possibly constant
when the tangent lies on the same outer edge. Split at outer
vertices and intersections with lines through inner edges or
inner and outer vertices, including the endpoints of coincident
edges; evaluate each cut directly. On every remaining open piece
the tangent and exit edges are fixed, hence the map is rational
fractional-linear, allowing constants. Intersect the successive
images with these cuts. A constant maps to one exact point.
On each final open piece the reach inequality has a quadratic
numerator and denominator of fixed nonzero sign. Decide its sign
on the interval, including a possible interior vertex of the
numerator, and test cut points by the pointwise map. A positive
answer gives an explicit polygon by the construction. If \(I=O\),
use its vertex count directly.

If a realizing polygon \(K\ne I\) has too few vertices, truncate
antipodally a vertex outside \(I\) by two short cuts. This adds
two vertices. If \(K=I\ne O\), some inner edge has relative interior
in \(\operatorname{int}O\); otherwise the two convex boundaries
coincide. Push its midpoint and its opposite slightly outward,
again adding two vertices. Iterate to obtain the exact count.
\end{proof}

There is also a necessary exact-normalization test on this order
interval. Let \(z\) range over the vertices of \(O\) on active
outer facets \(G_l\cdot z=d\), and \(u\) over vertices of \(H\) on
active inner facets of \(I\) with normals \(\nu\). If a matrix
\(T\) satisfies all strict rows
\[
 G_l\cdot Tz<0,\qquad \nu\cdot Tu>0,
\]
then for small positive \(\epsilon\),
\(H\subseteq(I_2+\epsilon T)K\subseteq\lambda H\) with
\(\lambda<d\) for every nested \(K\), where \(I_2\) is the
identity matrix. The finitely many outer equalities have strictly
negative derivative and the other tests have slack. The derivative
of the inverse at zero is \(-T\), putting the moving inner vertices
strictly inside their tangent cones. By the linear alternative,
the corresponding no-improvement condition is nonnegative dependence
of the signed rows. It is a necessary, rather than sufficient,
condition for optimality on the exact shell.

An exact finite application tests 11,298 frozen rational stationary
tuples. Of these, 9,835 admit no symmetric body with the prescribed
data: 9,373 also fail the earlier opposite-normer test and 462 pass it.
A further 1,368 admit a symmetric body but no symmetric polygon with
at most ten vertices, and 95 admit a polygon with exactly ten extreme
points. Of these 95, forty-three fail the strict metric deformation
test and 52 meet a necessary first-order condition only. The 785 tuples
on previously excluded parents have no live pieces; the other 10,513
lie in 10,913 live pieces with respective outcome counts 8,643, 577,
1,598 and 95. The A17 census checks each tuple by exact construction
or obstruction. Its angular-box consequences require separate tests.

\section{Centered trial prices in a general basis}\label{sec:trials}

Let \(X=(1,0),Y=(0,1)\) in arbitrary linear coordinates, and take
\(-1<a_1<a_2<1,\ -1<b_1<b_2<1\). The four signed row inequalities
of an enclosing quadrilateral \(Q\) have height one and rows
\[
 (1,-a_1),\quad(-b_1,1),\quad -(1,-a_2),\quad-(-b_2,1).
\]
Assume a symmetric convex body \(K\subseteq Q\) touches all four
sides. Set \(N=N_K\) and put
\[
 R_i=\frac{(1+a_i,1+b_i)}{1-a_i b_i},\qquad
 Z(a,b)=\frac{(1-a,-(1-b))}{1-ab},\qquad
 P_l=Z(a_2,b_1),\quad T_l=Z(a_1,b_2).
\]
The corners of \(Q\) are \(R_1,-P_l,-R_2,T_l\), and
\(Q\cap(-Q)\) has the vertex pairs \(X,R_1,Y,Z(a_2,b_2)\).
Let \(f\) agree with \(N\) at \(P_l,T_l\). Sublinearity gives \(N\le f\)
on the cone of these two lateral corners.

\begin{proposition}\label{prop:secant}
The inequality \(f(X)\le1\) holds for every admissible \(K\)
precisely when
\[
 (a_2-a_1)^2(1-b_1^2)
 \le(1-a_2)(b_2-b_1)
      [(1-a_2)(1+b_1)+(1+a_1)(1-b_2)].
 \tag{S}
\]
The counterpart for \(f(-Y)\) interchanges \(a,b\).
\end{proposition}
\begin{proof}
On the C line \(x-a_2y=1\), put \(s_0=-y\). The order is
\(X,T',Z(a_2,b_2),P_l\) where \(T'=T_l/((1,-a_2)\cdot T_l)\).
The three positive parameters are
\[
 s_T=\frac{1-b_2}{1-a_1+a_2(1-b_2)},\quad
 s_Z=\frac{1-b_2}{1-a_2b_2},\quad
 s_P=\frac{1-b_1}{1-a_2b_1}.
\]
With \(\lambda=s_T/s_P\), linearity gives \(f(X)\le1\) exactly
when \(N(T')\le(1-\lambda)+\lambda N(P_l)\).
If a C-side contact precedes or equals \(T'\), the convex
restriction of \(N\) is at least one and is one at the contact.
Its secant through \(T',P_l\), extrapolated to \(X\), is therefore
at most one.

Otherwise there is a C contact between \(T'\) and \(Z(a_2,b_2)\).
Let \(\psi\) equal one at \(R_1,Z(a_2,b_2)\). The chord joining an
A contact and a C contact cuts the triangle at \(X\) no deeper
than the opposite side \(R_1 Z(a_2,b_2)\). It therefore gives
\(N(X)\le\psi(X)\). Convexity along the C line gives
\(N(T')\le\psi(T')\); the strip bound gives \(N(P_l)\ge(b_2,-1)\cdot P_l\).
These bounds are attained by the admissible body
\(K_*=\conv(\pm R_1,\pm Y,\pm Z(a_2,b_2))\), whose edges lie
on the indicated rows. Writing \({\cal D}\) for the right side of
(S) minus the left side, substitution gives
\[
 1-f_{K_*}(X)=\frac{(1-b_2){\cal D}}
 {[(a_2-a_1)(1-b_1)+(b_2-b_1)(1-a_2)]
  [(1-a_2)(1+b_1)+(1+a_1)(1-b_2)]}.
\]
Both denominator factors are positive. For every \(K\) the two
cases give \(f_K(X)\le\max(1,f_{K_*}(X))\), proving the criterion.
\end{proof}
For example \(a=(-3/4,1/4), b=(-1/2,1/4)\) gives
\(f_{K_*}(X)=169/132>1\) even with positive prices along both
side directions. Thus positivity of the prices alone is insufficient.

Set \(E_0=1-f(X), F_0=1-f(-Y)\) and
\(S_0=2-E_0-F_0=f(X-Y)\). We need \(S_0>0\).

\begin{proof}[Positivity of \(S_0\)]
If \(X-Y\) belongs to the closed cone of \(P_l,T_l\), sublinearity
gives \(f(X-Y)\ge N(X-Y)>0\). Outside that cone,
\(a_1>b_2\) or \(b_1>a_2\). Exchanging \(X\) with \(-Y\) and
the two parameter lists reduces the second case to the first.
Thus assume \(b_1<b_2<a_1<a_2\). The segment from \(T_l\)
in direction \(-(X-Y)\) reaches \(-\mu Y\) with
\(\mu=(a_1-b_2)/(1-a_1b_2)>0\). It crosses the ray of \(P_l\)
at an interior point \(\lambda P_l\), \(\lambda>0\).

The contacts on the second and fourth supporting rows lie on
\([R_1,Y]\) and, after reflection, \([Y,-Z(a_2,b_2)]\).
Their chord intersects the positive \(Y\)-ray at least as far out as
the chord from \(R_1\) to \(-Z(a_2,b_2)\). Indeed these are
consecutive corner edges of \(Q\cap(-Q)\), and the linear row
equal to one at the latter two endpoints is at least one throughout
the two edges. Convexity therefore gives
\[
 N(Y)\le
 \frac{(1+a_1)(1-a_2b_2)+(1-a_2)(1-a_1b_1)}
 {(1+a_1)(1-b_2)+(1+b_1)(1-a_2)}.
\]
The third strip gives
\(N(T_l)\ge[1-a_1+a_2(1-b_2)]/(1-a_1b_2)\).
Denote the numerator and denominator of the first bound by
\(U_0,D_0\). All denominators are positive. The strict comparison
\(N(T_l)>\mu N(Y)\) follows if
\[
 (1-a_1+a_2(1-b_2))D_0-(a_1-b_2)U_0>0.
\]
The left side is affine in \(b_1\), so check its endpoints
\(-1\) and \(b_2\). At \(-1\) it equals
\[
 (1+a_1)\big[(1-a_1)^2(1+b_2)
 +(a_2-a_1)(1+a_1-3b_2+a_1b_2)\big].
\]
The last factor in parentheses is positive for \(b_2\le0\);
for \(0<b_2<a_1\) it exceeds \((1-a_1)^2\).
At \(b_1=b_2=b_c\), the expression factors as
\[
 (2a_1-a_2(1-b_c)-1-b_c)
 (a_1b_c-a_1+a_2b_c+a_2-2).
\]
The factors are strictly below \((a_2-1)(1+b_c)<0\) and
\(-(1-b_c^2)<0\), respectively. Both endpoint values are positive.
Hence convexity on the segment from \(T_l\) to \(-\mu Y\) gives
\(\lambda N(P_l)<N(T_l)\). Since \(f=N\) at \(P_l,T_l\),
a positive multiple of \(f(X-Y)\) is
\(N(T_l)-\lambda N(P_l)>0\), as required.
\end{proof}
For \(R_i=(x_i,y_i)\) define
\[
 p_i=x_i+y_i-1,\quad t_i=x_i-y_i,\quad
 p=\tfrac12(p_1+p_2),\quad t=\tfrac12(t_1+t_2),\quad
 j=\tfrac12(p_2-p_1)>0,\quad t_i=m p_i+\ell.
\]
Here \(p_i>0\) and \(|\ell|<1\), by the strictly decreasing
ratios \((1+t_i)/p_i=(1-b_i)/(1+b_i)\) and
\((1-t_i)/p_i=(1-a_i)/(1+a_i)\).
For \(R(a,b)=(x,y)\) and its \(p,t\), direct substitution yields
\[
 2f(Z(a,b))=S_0\left(1+\frac{1-t^2}{p}\right)+(E_0-F_0)t.
\]
Let \(R_*=(R_1+R_2)/2,\ a_*=(x_*-1)/y_*,\
b_*=(y_*-1)/x_*\), and \(L_0=j^2(1-\ell^2)/(p^2-\ell^2j^2)>0\).
The midpoint trial and sublinearity give the identity and estimate
\[
 \begin{split}
 W-\operatorname{cost}_K(Q)&\le f(2Z(a_*,b_*)-P_l-T_l)\\
 &=L_0[t(E_0-F_0)-S_0 t^2/p]
 \le L_0p(E_0-F_0)^2/(4S_0).
 \end{split}\tag{T}
\]
Here \(\operatorname{cost}_K(Q)\) need not equal \(V\).

\begin{proposition}\label{prop:transversal}
Take \(\epsilon_0>0\) such that both pairs
\((a_*\pm\epsilon_0,b_*\mp\epsilon_0)\) lie in the strip rectangle
and their top vertices lie in the cone of \(R_1,R_2\).
Then the middle bound in (T) improves by at least
\[
 \frac{4\epsilon_0^2}
 {\max_{\epsilon=\pm\epsilon_0}(1-(a_*+\epsilon)(b_*-\epsilon))}.
\]
Such \(\epsilon_0\) exists whenever the top rays are distinct.
\end{proposition}
\begin{proof}
Let \(g_1x+g_2y\) be a secant agreeing with \(N\) at the top
corners (on a common ray choose any such functional).
The intermediate strip rows form a valid centered parallelogram
containing \(K\). Its upper price is
\[
 {\cal F}(\alpha,\beta)=\frac{2(c_0+c_1\alpha+c_2\beta)}{1-\alpha\beta},
\]
where \(c_0=g_1+g_2+S_0,\ c_1=g_1-1+E_0,\
c_2=g_2-1+F_0\). Both upper gauges follow by sublinearity on their
respective cones. Put \(D(\epsilon)=1-(a_*+\epsilon)(b_*-\epsilon)\),
\(D_0=D(0)\), \(\gamma=a_*-b_*\),
\(N_0=D_0{\cal F}(a_*,b_*)/2\).
Subtracting prices gives exactly
\[
 {\cal F}(a_*+\epsilon,b_*-\epsilon)-{\cal F}(a_*,b_*)
 =\frac{2\{\epsilon[(c_1-c_2)D_0-\gamma N_0]-N_0\epsilon^2\}}
 {D_0D(\epsilon)} .
\]
Choose the sign making the linear term nonpositive.
The midpoint trial has four enclosing vertices, each of gauge at
least one, so its upper price is at least four. This proves the
correction. The midpoint strip parameters lie strictly between
the ends. If the top cone is nondegenerate, its midpoint is
strictly inside, allowing a positive perturbation in both signs.
\end{proof}

A second improvement retains the top corner on its chord,
\(R_\sigma=R_*+\sigma(R_2-R_1)/2\), \(-1\le\sigma\le1\).
The affine interpolation of \(N(R_i)\) and the lateral secant
give an upper price difference of the form
\[
 \frac{A_0}{p+\sigma j}+(B_0j-\Delta)\sigma+\mathrm{constant},
\]
where
\[
 A_0=S_0(1-\ell^2),\quad B_0=(E_0-F_0)m-S_0m^2,\quad \Delta=N(R_1)-N(R_2).
\]
It is strictly convex. If \(\kappa=B_0j-\Delta>0\) and
\(q=\sqrt{A_0j/\kappa}\in[p-j,p+j]\), its minimizer gives
the exact additional improvement \(A_0(q-p)^2/(pq^2)\).
Otherwise the minimum is at an endpoint. In the interior of the
full two-strip region where the secant price applies,
\({\cal F}_{\alpha\alpha}=2\beta{\cal F}_\alpha/(1-\alpha\beta)\)
and its reflected formula hold. At a stationary point the
diagonal entries vanish and the off-diagonal entry is
\({\cal F}/(1-\alpha\beta)>0\). Every interior critical point
is a strict saddle.

The transversal formula also permits unequal one-sided perturbations
at any feasible chord point. Suppose the perturbation direction is
\((u_0,-1)\) with \(u_0>0\), and both radii \(e_+,e_->0\) are
feasible in the same two secant cones. Write \(D=1-\alpha\beta\)
and \(J_0={\cal F}(\alpha,\beta)\). The shifted denominator is
\(D(v)=D+(\alpha-u_0\beta)v+u_0v^2\) and the numerator is
affine in \(v\). The weighted mean of the two trial prices with
weights proportional to \(e_-D(e_+)\), \(e_+D(-e_-)\) is
\[
 \frac{D J_0}{D+u_0e_+e_-}.
\]
Thus the cheaper trial saves at least
\(u_0e_+e_-J_0/(D+u_0e_+e_-)\). This estimate can be applied at
the same shifted chord corner, retaining a single gauge difference
\(\delta=N(R_2)-N(R_1)\) in all price inequalities. It avoids
independently selecting that difference for each trial. The A20
campaign implements this shared-price comparison and proves
nine whole-parent and eight partial exclusions of 25 assigned
parents. The matched conditioning comparison found no
additional excluded volume attributable solely to joining its
price inequalities. The finite ledger keeps the separate
geometric refinements and this zero-gain result.

Rational examples attain the last inequality of (T) for the
midpoint trial with \(E_0\ne F_0\). The A19 certificate records
2,925 such cases and cheaper centered trials for two of them.
This proves sharpness of the factor \(1/4\) in the trial-price
chain. Sharpness for the actual centered index remains open.
The transversal estimate requires a common top ray for nonzero
exact equality in (T), and the chord derivative then requires
\(\Delta=B_0j-A_0j/p^2\).

\section{An exact obstruction to price-only exclusions}
\label{sec:obstruction}

A rational example on the exact metric shell explains why a
high-gap inequality alone may leave actual bodies in an angular
relaxation. All displayed decimals are exact. Set
\[
 \begin{gathered}
 C=.2988524558286073,\quad l=.5993406066078498,\\
 s=-h/C,\quad A=-h/(1+s),\quad u=1+Ah,\quad d=1+h.
 \end{gathered}
\]
\[
 \begin{gathered}
 X=(d+s,d),\quad U=(u-d,u),\quad L=(d,l),\\
 n=(u-Cd)^{-1},\quad a=(A,1-A)/(d+As),\quad T=L/(a\cdot L).
 \end{gathered}
\]
Let \(M\) be the intersection of the line through \(T,-nU\) with
the line through \((1,0),L\). Define
\[
 K_{\rm rat}=\conv\{\pm M,\pm L,\pm(1,1),\pm X,\pm U\}.
\]
The exact-contact and gauge proofs are
under \supp{extensions/A18/proof}, specifically
the construction, count, tangent, minimum, metric and centered-minimum notes (07 and 09--13).
The signed vertex and facet tests give exactly ten extreme points
and \(H\subseteq K_{\rm rat}\subseteq dH\). The exact metric proof
uses the contact constraints and all-map reduction to establish
\(\dd(K_{\rm rat},H)=d\).
For the unrestricted quadrilateral put
\(r=M_y,\ z=M_x-M_y\), \(B'=(d-z)/(u+r)\),
\(D'=(nd-z)/(nu+r)\). With \(n_i=(i,1-i)\) and
\(m_i=(-1,1-i)\), define
\[
 b'=m_{B'}/(z+B'r),\quad c'=n_C,\quad e'=m_{D'}/(z+D'r).
\]
The four rows \(a,b',-c',-e'\), at height one, have successive
corners \(U,-P_0,-nU,T\), where \(c'P_0=1\), \(b'P_0=-1\).
With \(f_0=(1,-h/l)\), their rational cost is
\[
 Q_*=1+n+f_0\cdot P_0+f_0\cdot T\simeq5.814519958870036.
\]
The construction and exact fraction are in
\supp{extensions/A18/proof/07-construction.md} and
\supp{extensions/A18/certificates/witness.json}.
The 31,575-node tangent tree verifies
its unrestricted optimality, with the separate vertex cardinality
bound and the polar knots and faces included.

For the centered minimum put \(Y=-M\), \(U=\xi X+\eta Y\),
\(\rho=\xi+\eta,\ \theta=(\xi-\eta)/\rho\).
Let \(P_1\) be the unit-height polar row through \(M,L\),
\(\Delta=1-P_1X,\ c=1-\Delta/2\), and
\[
 A_1=1/\rho-c\theta^2+\Delta\theta/2,\qquad B_1=c(1-\theta^2).
\]
The exact radical minimum is \(2(A_1+B_1)+4\sqrt{A_1B_1}\).
The check over 156 polar cells and 413 segments establishes this
minimum with an actual equality trial. Exact comparisons give
\[
 6.03182716402633\cdot10^{-14}
 <G(K_{\rm rat})-\frac{16036274349}{10^{15}}
 <6.03182716402634\cdot10^{-14}.
\]
The independent CP139 height and gap audit further places
\(G(K_{\rm rat})-g_0\) between \(6.00369851735\cdot10^{-14}\)
and \(6.00369851736\cdot10^{-14}\). Its gap exceeds the switch
gap \(g_0\). The earlier height audit records that all 24 copies in
the former strict-far frontier fail an inherited support-height bound.
After the hexagon symmetry \((x,y)\mapsto(y,y-x)\), exact interval
evaluation with the isolated reference gives
\(1<\dd(K_{\rm rat},B)<1+10^{-16}\) and
\(5.34\cdot10^{-21}<G(B)-G(K_{\rm rat})<5.35\cdot10^{-21}\).
The example shows that the high-gap price relaxation retains an actual
body extremely close to \(B\). Its role is to diagnose that relaxation;
it supplies no separate evidence for the global distance comparison in
Theorem~\ref{thm:main}.

\paragraph{Exact exclusions and their limits.}
One inequality coupling a corner normer to every support of
the same body is
\[
 h_i(w_j\cdot q_j)+n_i\cdot q_j\ge0,
\]
because \(-n_i/h_i\in K^\circ\). Exact rational motion certificates
use this and other common contact relations. A fixed interior
angle and normer obstruction used in A15 persists under angular
and normer refinement of the frozen price family. A16 establishes
61 strict gains on identical angular boxes through common-polar
cuts, and A17 strengthens witness-level tests using full
common-body realization. The support ledger records the finite
counts, scope, failed refinements, and exact replay programs.
These earlier exclusion campaigns do not supply the universal
coverage theorem by themselves.